\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Noise stability of ranked voting under Condorcet criteria},
 pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\CWC}{\mathrm{CWC}}
\newcommand{\CLC}{\mathrm{CLC}}
\newcommand{\Sm}{\mathrm{Sm}}
\newcommand{\all}{\mathrm{all}}

\newcommand{\Prob}{\mathbb P}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ph}{\varphi}
\newcommand{\argmax}{\operatorname*{arg\,max}}

\calclayout
\allowdisplaybreaks[1]
\title[Noise stability of ranked voting]{Noise stability of ranked voting\\ under Condorcet criteria}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{January 1, 2027}

\begin{document}

\begin{abstract}
Voters submit independent uniform rankings. Each ballot is retained with
probability \(r\) and otherwise resampled independently. We disprove
Heilman's Borda Count is Stablest conjecture. For each nonempty compact interval
\(J\subset(0,1)\), there is a constant \(c_J>0\) such that, for all
sufficiently large \(k\) and every \(\tau>0\), we construct a balanced
deterministic rule on \(k\) candidates with maximum influence below \(\tau\).
It selects from the Smith set on every profile and achieves at least
\(1+c_J\) times the limiting Borda agreement probability for every \(r\in J\).
Under the Condorcet winner criterion, fix \(k\ge3\) and \(0<r<1\).
For each sufficiently small \(s>0\), no sequence of balanced rules with
vanishing maximum influence is asymptotically optimal at both \(r\) and \(s\).
The proof uses an equal-mass exchange that strictly improves every balanced
deterministic Gaussian rule satisfying the winner criterion and defined by
finitely many hyperplanes.
\end{abstract}
\maketitle

\section{Ranked ballots and noise stability}\label{sec:model}

How likely is an election to return the same winner after a random
fraction of the ballots is replaced? Heilman~\cite[Conjecture~4.3 and
Problem~6.2]{Heilman} asks how large this probability can be when every
candidate has the same chance of winning and no voter has much influence.
One question excludes a candidate who loses every pairwise contest.
The other requires the election of a candidate who wins every such contest.

Let \(X=(\pi_1,\ldots,\pi_n)\) consist of independent uniform permutations
of \(\{1,\ldots,k\}\), with a larger rank \(\pi_t(i)\) indicating a
stronger preference for \(i\). Independently for each \(t\), retain
\(\pi_t\) with probability \(r\) and replace it by an independent uniform
permutation otherwise. Write \(Y\) for the resulting profile.
A rule \(f:S_k^n\to\Delta_k\) assigns a probability vector to each
profile. A deterministic rule takes values in the vertices \(e_1,\ldots,e_k\)
of the probability simplex. Its noise stability is the probability of
electing the same candidate twice. For a general rule we use independent
randomizations given the two profiles, so that
\[
 S_r(f)=\E\langle f(X),f(Y)\rangle .
\]
We call the rule \emph{balanced} if \(\E f_i(X)=1/k\) for every \(i\). Write
\(X_{-t}\) for the profile without ballot \(t\), and let \(X^{(t)}\) resample
only that ballot. Define
\[
 \Inf_t(f_i)=\E\Var(f_i(X)\mid X_{-t})
     =\tfrac12\E(f_i(X)-f_i(X^{(t)}))^2,\qquad
 I(f)=\max_{t,i}\Inf_t(f_i).
\]

\subsection*{Pairwise majorities}
Put
\[
 u_{ij}(\pi)=\operatorname{sgn}(\pi(i)-\pi(j)),\qquad
 M_{ij}=n^{-1/2}\sum_{t=1}^n u_{ij}(\pi_t).
\]
Write \(i\to j\) when \(M_{ij}>0\). A Condorcet winner beats every
other candidate, and a Condorcet loser loses to every other candidate.
The Condorcet winner criterion (\(\CWC\)) requires \(f_i=1\)
when \(i\) is a Condorcet winner. For the Condorcet loser criterion
(\(\CLC\)) we require \(f_j=0\) whenever \(j\) is a Condorcet loser.
For randomized rules this implies \(f(x)\ne e_j\), the literal reading of
\(f(x)\ne j\) in \cite[Definition~4.1]{Heilman}. The two conditions agree for deterministic
rules.

Call a nonempty set dominating if every member beats every nonmember.
Two dominating sets are nested, since a candidate in each of their two
differences would have to beat the other. Thus even with tied margins
there is a smallest dominating set, the \emph{Smith set}. A Condorcet
winner forms a dominating singleton. The complement of a Condorcet loser
is dominating. A rule supported on the Smith set on every profile therefore
satisfies both criteria.

\subsection*{The Borda benchmark}
Borda elects a candidate with the highest sum of ranks. In a tie for
first place we use the uniform distribution on all \(k\) candidates,
as in \cite[Definition~4.2]{Heilman}. Let \(G,G'\) be independent standard
Gaussian vectors in \(\R^k\) and \(H=rG+\sqrt{1-r^2}G'\). Then
\[
 s_k(r):=\lim_{n\to\infty}S_r(\mathrm{Bor}_{k,n})
 =\Prob\{\argmax_i G_i=\argmax_i H_i\}.
\]
Indeed, the centered rank vector has coordinate sum zero. Permutation
symmetry makes its covariance a positive multiple of the orthogonal
projection onto the zero-sum subspace. The cross-covariance with the
perturbed vector is \(r\) times that covariance. Apply the joint central
limit theorem and note that subtracting the coordinate mean preserves
the maximizer. Gaussian ties have probability zero.

For \(\mathcal A\in\{\all,\CLC,\CWC,\Sm\}\), where \(\all\) imposes no
voting criterion and \(\Sm\) denotes the Smith condition, set
\begin{equation}\label{eq:B}
 B_k^{\mathcal A}(r)=\lim_{\tau\downarrow0}
 \sup\{S_r(f): n\ge1,\ f\text{ balanced and satisfying }\mathcal A,\ I(f)\le\tau\}.
\end{equation}
The limit exists by monotonicity. For example, choose the highest scorer
under Borda within the Smith set and break ties using the first ballot.
By symmetry this rule is balanced, and \(I(f)\to0\). Resampling one ballot can change the result only
if some unnormalized margin or score difference is within \(2k\) of zero,
an event of probability \(o(1)\) for fixed \(k\) by the central limit
theorem. Heilman's Conjecture~4.3 would imply \(B_k^\CLC(r)\le s_k(r)\).

\subsection*{Main results}
\begin{maintheorem}\label{thm:A}
For every nonempty compact interval \(J\subset(0,1)\) there is a
\(c_J>0\) such that, for all sufficiently large \(k\) and every
\(\tau>0\), there exist \(n\) and a balanced deterministic rule \(f\)
on \(n\) ballots with \(I(f)<\tau\) that selects from the Smith set
on every profile and satisfies
\[
 S_r(f)>(1+c_J)s_k(r)\qquad\text{for every }r\in J.
\]
\end{maintheorem}

A sequence of balanced rules satisfying \(\mathcal A\) with \(I(f_n)\to0\)
is asymptotically optimal at \(r\) if \(S_r(f_n)\to B_k^{\mathcal A}(r)\).
Theorem~\ref{thm:A} compares one rule with Borda throughout an interval.
Under the winner criterion, even two correlations can require different
asymptotically optimal sequences.

\begin{maintheorem}\label{thm:B}
Fix \(k\ge3\) and \(0<r<1\). There exists \(s_0\in(0,r)\) such that,
for each \(0<s<s_0\), no sequence of balanced \(\CWC\) rules with
vanishing maximum influence is asymptotically optimal at both \(r\) and
\(s\). This holds also for randomized rules.
\end{maintheorem}

In the Gaussian limit the pairwise margins are linear functions of a
standard Gaussian vector. A rule defined by finitely many hyperplanes
is constant almost everywhere on each open cell of their arrangement.
Section~\ref{sec:tournament} specifies the law of the margins. We impose
the Gaussian voting criteria up to null sets.

\begin{maintheorem}\label{thm:C}
Let \(k\ge3\), \(0<r<1\) and \(d\ge\binom{k}{2}\). In the Gaussian
model on \(\R^d\), every balanced deterministic \(\CWC\) rule defined by
finitely many affine hyperplanes admits a strict increase in \(S_r\)
by exchanging the labels of two balls of equal Gaussian measure in
the region with no Condorcet winner.
\end{maintheorem}

For Theorem~\ref{thm:A} we use the construction of Zhang and
Yang~\cite[Section~6]{ZY} and Lu~\cite[Sections~2--3]{Lu}, which reserves
some candidates for the event that the other scores have a low maximum.
The probability that the Gaussian majority tournament is strongly
connected controls the cost of imposing the Smith condition.
For Theorem~\ref{thm:B}, maximizing the first-order term of stability at zero
forces a limiting rule of the form covered by Theorem~\ref{thm:C}.
A local exchange then improves it at the fixed correlation \(r\).

\section{Strong connectivity of the Gaussian majority tournament}\label{sec:tournament}

We first let the number of voters tend to infinity with the number \(k\) of candidates fixed. We then study the resulting Gaussian tournament as \(k\) tends to infinity.

\subsection*{The Gaussian limit}
Equip the space of functions of one ballot with the \(L^2\) inner product for the uniform measure. Put \(D=\binom{k}{2}\). The \(D\) functions \(u_{ij}\) with \(i<j\) are linearly independent. Indeed, interchanging adjacent candidates \(i,j\) in a ranking changes only their mutual comparison. Embed their span isometrically in \(\R^d\), \(d\ge D\), and use \(u_{ij}\) also for the resulting unit vectors. For a standard Gaussian vector \(x\), write \(m_{ij}(x)=\langle x,u_{ij}\rangle\). By the multivariate central limit theorem, \(M\) converges in distribution to \(m\) for fixed \(k\). The law of \(m\) has a strictly positive density on the space of skew-symmetric matrices.

Let \(Z_i\), \(1\le i\le k\), and \(E_{ij}\), \(i<j\), be independent standard normal random variables, and set \(E_{ji}=-E_{ij}\). Then
\[
 (m_{ij})_{i<j}\ \overset{\mathrm{law}}=\
 \left((Z_i-Z_j+E_{ij})/\sqrt3\right)_{i<j}.                    \tag{2}
\]
Both vectors are centered Gaussian, so it suffices to compare covariances. Disjoint edges have covariance zero. Two distinct edges with a common initial vertex have covariance \(1/3\), since the shared candidate ranks between the other two with probability \(1/3\). Reversing an edge changes the sign of the corresponding variable.

\begin{lemma}\label{lem:conn}
Orient the edge from \(i\) to \(j\) when \(m_{ij}>0\). Let \(p_k\) be the probability that the resulting tournament is strongly connected, so that there is a directed path from \(i\) to \(j\) for every ordered pair of distinct vertices. Then
\[
                    1-p_k=O(\sqrt{\log k}/k).                 \tag{3}
\]
\end{lemma}

\begin{proof}
Write \(R=\sqrt{2\log k}\) and let \(\Phi\) be the standard normal distribution function. First consider the set of vertices with \(|Z_i|\le0.70R\). Fix an ordered pair \(i,j\) and condition on values of \(Z_i,Z_j\) in this range. For each \(h\ne i,j\), the conditional probability of \(\{|Z_h|\le1,\ i\to h\to j\}\) is at least
\[
 \Prob(|Z_h|\le1)\Phi(-0.70R-1)^2=k^{-0.98+o(1)}.
\]
For large \(k\), any such \(h\) also belongs to the set. These events are conditionally independent as \(h\) varies. By a union bound over ordered pairs, the probability that some pair in the set lacks such a path is at most
\(k^2\exp(-k^{0.02+o(1)})\), which decays faster than any power of \(k^{-1}\). A binomial tail bound gives the same superpolynomial decay for the probability that the set has fewer than two vertices.

Next condition on \(Z_i\) with \(0.70R< Z_i\le1.32R\). For each \(h\ne i\), the conditional probability that \(Z_h\in[0.65R,0.66R]\) and \(h\) beats \(i\) is at least
\[
 0.01R\,\Phi'(0.66R)\Phi(-0.67R)
       =k^{-0.66^2-0.67^2+o(1)}.
\]
The reverse edge is more likely on this interval. By conditional independence, the probability that \(i\) lacks an edge in either direction to the first set is at most \(2\exp(-k^{1-0.66^2-0.67^2+o(1)})\), where \(0.66^2+0.67^2<1\). The same bound holds for negative scores by symmetry. A union bound over \(i\) shows that all vertices with \(|Z_i|\le1.32R\) lie in one strongly connected component except on an event whose probability decays faster than any power of \(k^{-1}\). The probability of two or more vertices outside this range is at most \(k^{2-2(1.32)^2+o(1)}=o(1/k)\). If exactly one vertex lies outside the range and the tournament fails to be strongly connected, that vertex must be a Condorcet winner or loser. Otherwise it has edges in both directions to the component.

Write \(\ph=\Phi'\) and \(\bar\Phi=1-\Phi\). By (2), conditional on \(Z_i\), the comparisons of \(i\) with its opponents are independent, each with win probability \(\Phi(Z_i/\sqrt2)\). The probability of a Condorcet winner is
\[
 q_k=k\E\big[\Phi(Z_i/\sqrt2)^{k-1}\big]
    =2\sqrt\pi\,k\int_0^1\ph(\Phi^{-1}(u))u^{k-1}\dd u .
\]
The second equality uses the substitution \(Z_i=\sqrt2\,\Phi^{-1}(u)\). The Mills ratio bounds give
\(\ph(\Phi^{-1}(1-v))\le C v\sqrt{\log(e/v)}\) for \(0<v<1\).
Setting \(t=k(1-u)\) and using \((1-t/k)^{k-1}\le e^{-t/2}\), we obtain
\[
 q_k\le\frac{C\sqrt{\log k}}k
 \int_0^\infty t(1+\sqrt{|\log t|})e^{-t/2}\dd t
 =O(\sqrt{\log k}/k).
\]
The probability of a Condorcet loser is also \(q_k\), so \(1-p_k\le 2q_k+o(1/k)\).
\end{proof}

\section{Enforcing the Smith criterion}

\begin{proposition}\label{prop:transfer}
For every \(k\ge3\) and \(0<r<1\),
\[
 p_k^2 B_k^\all(r)\le B_k^\Sm(r)\le B_k^\all(r).
\]
For any given balanced rule \(F\), the construction for the lower bound is independent of \(r\) and preserves determinism.
\end{proposition}

\begin{proof}
The upper bound follows from the definition. Fix a balanced rule \(F\) on \(n\) ballots and add \(N\) independent ballots. Let \(A_N\) be the event that the new ballots alone give a strongly connected majority tournament and every pairwise margin on these ballots exceeds \(n\) in absolute value, before normalization. On \(A_N\), the original ballots cannot reverse or tie any comparison. A strongly connected tournament has no nonempty proper dominating set, since no vertex outside such a set could reach it. Thus the Smith set consists of all candidates. Define \(F_N\) on \(A_N\) to return \(F\) on the original ballots. On \(A_N^c\), choose the candidate in the Smith set with the highest Borda score, computing both the set and the scores from all ballots. Break ties according to the first ballot.

On \(A_N\), balance follows from independence of the two blocks of ballots. The event \(A_N^c\) is invariant under relabeling, and the rule on this event is equivariant. Hence \(F_N\) is exactly balanced. Resampling a ballot changes any pairwise margin by at most \(2\) and any Borda score difference by at most \(2(k-1)\). Suppose that all unnormalized margins on the new ballots are more than \(2\) away from both \(n\) and \(-n\), and that on the full profile all unnormalized margins and all Borda score differences exceed \(2\) and \(2k\), respectively, in absolute value. Then resampling any ballot leaves both the indicator of \(A_N\) and the choice under the fallback rule unchanged. For fixed \(n,k\), the central limit theorem and a finite union bound show that these conditions fail with probability \(o_N(1)\), uniformly over the ballot resampled. Hence
\(I(F_N)\le I(F)+o_N(1)\).

Generate the two blocks of new ballots by applying independent noise with retention probability \(\sqrt r\) to a common block of independent uniform ballots. This gives the desired coupling with retention probability \(r\). Conditional on the common block, let \(P_N\) be the probability of \(A_N\) after one perturbation. The probability that \(A_N\) holds for both blocks is
\(\E P_N^2\ge(\E P_N)^2=\Prob(A_N)^2\). This joint event is independent of the pair of original profiles, and the inner product of the outputs is nonnegative on its complement. Thus
\[
 S_r(F_N)\ge \Prob(A_N)^2 S_r(F)\qquad(0<r<1).
\]
By the central limit theorem, \(\Prob(A_N)\to p_k\). For fixed \(r\), take a sequence of balanced rules with \(I(F)\to0\) and \(S_r(F)\to B_k^\all(r)\). For each rule choose \(N\) large enough that both the influence error and \(|\Prob(A_N)-p_k|\) tend to zero along the sequence. This proves the lower bound.
\end{proof}

\section{Reserved candidates and exact balance on ballots}

\subsection*{The Gaussian rule}
We follow Zhang and Yang~\cite[Section~6]{ZY} in reserving a group of candidates and apply Lu's simplex rule within that group~\cite[(2.1)]{Lu}. Reserve \(b\) candidates, where \(1\le b<k\), and put \(m=k-b\), \(\delta=b/k\). Define \(t\) and \(\mu\) by
\[
         \Phi(t)^m=\delta,\qquad \mu=-\log\delta.
\]
Draw \(k\) independent standard normal scores. If the largest of the first \(m\) scores exceeds \(t\), choose the candidate attaining that maximum. Otherwise choose the highest scorer among the last \(b\) candidates. By symmetry within each group, every candidate wins with probability \(1/k\), since \((1-\delta)/m=\delta/b=1/k\). Denote this rule by \(A\). Conjecture~4.3 requires equal winning probabilities and allows rules that depend on the labeling.

\subsection*{Discrete realization}
Split \(kN_0\) ranked ballots into \(k\) blocks of size \(N_0\). For each block, use the sum of \(u_{12}\) over the block divided by \(\sqrt{N_0}\) as its score. Apply \(A\) to these scores, breaking ties in a fixed order. For fixed \(k\), the multivariate central limit theorem gives joint convergence of the scores before and after the perturbation to \(k\) independent Gaussian pairs, each with correlation \(r\). The decision boundary lies in a finite union of hyperplanes and hence has Gaussian measure zero. Resampling one ballot changes just one score by at most \(2/\sqrt{N_0}\), so the maximum influence tends to zero.

The \((k!)^{kN_0}\) profiles are equiprobable, and their number is divisible by \(k\). Reassign profiles from candidates with more than their share to those with fewer until the counts agree. The fraction reassigned equals the total variation distance between the initial output law and the uniform law, hence is \(o(1)\). For both a single resampling and the noise coupling, the probability that either profile lies in the modified set is at most twice this fraction. The corrected rule is therefore exactly balanced, its maximum influence still tends to zero, and its stability converges to \(S_r(A)=\Prob(A(G)=A(H))\).

The convergence of the stabilities is uniform on compact subintervals of \((0,1)\). Indeed, if \(r_{N_0}\to r\), the multivariate central limit theorem for triangular arrays gives the limit \(S_r(A)\), as the summands before normalization are uniformly bounded. Compactness and continuity of \(S_r(A)\) in \(r\) give uniform convergence. The construction in Proposition~\ref{prop:transfer} now enforces the Smith criterion on every profile with a factor \(\Prob(A_N)^2\) in the stability bound that is independent of \(r\).

\subsection*{The Smith criterion in Gaussian space}
Choose \(k\) orthonormal directions orthogonal to the span of the comparison vectors and use the corresponding Gaussian coordinates as independent scores. Apply \(A\) when the majority tournament is strongly connected. Otherwise choose the highest scorer in the Smith set. Independence gives balance in the first case and symmetry under relabeling gives balance in the second. Write the two correlated Gaussian vectors as
\(\sqrt r\,Z_0+\sqrt{1-r}\,Z_j\), \(j=1,2\), with \(Z_0,Z_1,Z_2\) independent standard Gaussian vectors. Given \(Z_0\), the tournaments are independent and identically distributed, so the probability that both are strongly connected is at least \(p_k^2\). The pair of score vectors is independent of the pair of tournaments. Thus the stability of this rule is at least \(p_k^2 S_r(A)\).

In the coordinates of Heilman~\cite[Definition~4.1]{Heilman}, we have \(u_{ij}=y^{(i,j)}/\sqrt{k!}\), and \(d\ge k!+k-1\) gives \(d-D\ge k\). We impose the Gaussian constraints almost everywhere, since the weak inequalities in that definition would exclude every candidate at the origin if imposed pointwise. The regular simplex with vertices \(e_i-k^{-1}\sum_j e_j\) selects the largest coordinate, so its stability is \(s_k(r)\). Rotations and extra coordinates leave this value unchanged. The strict comparison in Section~\ref{sec:gain} therefore also disproves \cite[Conjecture~4.5]{Heilman} for partitions into \(k\) cells under this almost-everywhere convention.

\subsection*{Agreement in the first group}
Let \(\ph_r,F_r\) denote the density and distribution function of a bivariate normal vector with standard normal marginals and correlation \(r\). Conditioning on the two scores of a given candidate in the first group and summing over the \(m\) candidates gives the probability that both elections select the same candidate from this group,
\[
 A_{m,k}(r)=m\int_{x>t,\ y>t}\ph_r(x,y)F_r(x,y)^{m-1}\dd x\dd y.
 \tag{4}
\]
Integrating over the whole plane gives \(s_m(r)\). Since \(S_r(A)\ge A_{m,k}(r)\), it suffices to compare (4) with \(s_k(r)\).

\section{Agreement of the maximizing indices}

Fix \(0<r_{\max}<1\) and let \(m\to\infty\). All error bounds below are uniform for \(0\le r\le r_{\max}\). Let
\[
\begin{gathered}
 \lambda=\frac r{1+r},\quad a=1-\lambda,\quad \beta=1-2\lambda,\\
 L_m=\log m,\quad \ell_m=\log L_m,\quad h_m=\ell_m^2/L_m.
\end{gathered}
\]
Write \(z_m=\Phi^{-1}(1-1/m)\), and set \(u=m\bar\Phi(x)\), \(v=m\bar\Phi(y)\). Define
\[
\begin{aligned}
 D_m&=\frac{e^{\lambda z_m^2}}{\sqrt{1-r^2}},\qquad
 Q=\frac{\ph_r(x,y)}{D_m\ph(x)\ph(y)},\\
 Q&=\exp\left(\frac{\lambda}{2}(x^2+y^2-2z_m^2)
            -\frac{r(x-y)^2}{2(1-r^2)}\right).
\end{aligned}
\]
Use the same change of variables with scale \(m\) in both \(s_m\) and \(s_{m+1}\), and abbreviate \(F_r(x,y)\) to \(F_r\). Subtraction gives
\[
\begin{aligned}
s_m&=\frac{D_m}{m}\int_{(0,m)^2} QF_r^{m-1}\dd u\dd v,\\
m(s_m-s_{m+1})&=\frac{D_m}{m}\int_{(0,m)^2} QF_r^{m-1}\big[m(1-F_r)-F_r\big]\dd u\dd v.
\end{aligned}
\]

\subsection*{The main region}
For \(L_m^{-12}\le u,v\le 30L_m\), the expansion
\(\bar\Phi(x)=\ph(x)x^{-1}(1+O(x^{-2}))\) first gives \(x^2=2L_m+O(\ell_m)\). Taking the ratio of the tails at \(x\) and \(z_m\) then yields
\(x^2-z_m^2=-2\log u+O(\ell_m/L_m)\). The analogous estimate for \(y\) gives
\((x-y)^2=O(\ell_m^2/L_m)\), so
\(Q=(uv)^{-\lambda}(1+O(h_m))\).

Throughout \(0<u,v\le30L_m\), we have \(x,y\ge\sqrt{2L_m-O(\ell_m)}\). Since \(G_1+H_1\) has variance \(2(1+r)\),
\[
 m\Prob(G_1>x,H_1>y)
 \le m\exp\left(-\frac{(x+y)^2}{4(1+r)}\right)
 \le m^{1-2/(1+r_{\max})+o(1)}.
\]
Inclusion-exclusion and the expansion of \(\log F_r\) at \(F_r=1\) give
\[
 m(1-F_r)=u+v+O(m^{-c}),\qquad
 F_r^{m-1}=e^{-u-v}(1+O(m^{-c'})),
\]
where \(c,c'>0\) depend only on \(r_{\max}\).

\subsection*{The remainder}
For \(0<u,v\le30L_m\), the Mills ratio bounds also give
\(e^{(x^2-z_m^2)/2}\le C z_m/(ux)\le C'/u\), so \(Q\le C(uv)^{-\lambda}\). The factor \(m(1-F_r)-F_r\) has absolute value at most \(1+u+v\). Since \(a>1/2\),
\(\int_0^{L_m^{-12}}u^{-\lambda}\dd u=L_m^{-12a}/a=O(L_m^{-6})\).
Thus, with or without this factor, the contribution from the part of the square where either variable is below \(L_m^{-12}\) is \(O(L_m^{-6})\) after factoring out \(D_m/m\).

If \(\max(u,v)>30L_m\), then \(F_r^{m-1}\le (1-30L_m/m)^{m-1}\le m^{-29}\) for large \(m\). Also \(\int_{(0,m)^2}Q\dd u\dd v=m^2/D_m\), and the factor has absolute value at most \(m+1\). On the main region the factor differs from \(u+v-1\) by \(O(m^{-c}+L_m/m)\). The weight \((uv)^{-\lambda}e^{-u-v}(1+u+v)\) has uniformly bounded integral, with an exponentially small tail beyond the square. Integrating gives
\[
 s_m=\frac{D_m}{m}\Gamma(a)^2(1+O(h_m)),\qquad
 \frac{m(s_m-s_{m+1})}{s_m}=\beta+O(h_m).                     \tag{5}
\]
The second formula uses the fact that \(u+v-1\) has mean \(2a-1=\beta\) under the product of two \(\Gamma(a,1)\) laws.

\section{Correlations for which the Borda bound fails}\label{sec:gain}

\subsection*{Proof of Theorem~A}
Take \(r_{\max}\ge\max J\). Fix \(M>0\) and let \(b=\lfloor e^{-M}k\rfloor\). In the new coordinates the domain in (4) is
\(0<u,v<d_m=m(1-e^{-\mu/m})\), where \(d_m\to M\). By (5) and its proof,
\[
 \frac{A_{m,k}(r)}{s_k(r)}\longrightarrow
 (1-e^{-M})^{-\beta}
 \left(1-\frac{\int_M^\infty u^{a-1}e^{-u}\dd u}{\Gamma(a)}\right)^2.
\]
Indeed, the normal tail expansion gives \(z_m^2=2\log m-\log(4\pi\log m)+o(1)\), so
\((D_m/m)/(D_k/k)\to(1-e^{-M})^{-\beta}\). The convergence is uniform on \(J\).

The tail integral is at most \(M^{-\lambda}e^{-M}\). Since \(\lambda,\beta\) are bounded away from zero on \(J\), we may choose \(M\) so that \(2M^{-\lambda}/\Gamma(a)<\beta\) throughout \(J\). The squared factor then exceeds \(1-\beta e^{-M}\), which by concavity is at least \((1-e^{-M})^\beta\). Thus the continuous limiting function has minimum strictly greater than one.

By (3), there is a \(c_J>0\) such that for all sufficiently large \(k\),
\(p_k^2 A_{m,k}(r)>(1+2c_J)s_k(r)\) for every \(r\in J\). Fix such a \(k\) and any \(\tau>0\). Since \(\min_{r\in J}s_k(r)>0\), uniform convergence in the discrete realization and the construction in Proposition~\ref{prop:transfer} allow us to choose first \(N_0\) and then \(N\) sufficiently large to obtain a deterministic, exactly balanced rule \(f\) satisfying the Smith criterion, with \(I(f)<\tau\) and \(S_r(f)>(1+c_J)s_k(r)\) for every \(r\in J\).\qed

For example, fix \(r=1/2\), a compact interval \(J\subset(0,1)\) containing \(r\), and a sufficiently large \(k\). Take \(\varepsilon=c_Js_k(r)/2>0\). For every \(\tau>0\), Theorem~A gives a rule on finitely many ballots that violates the bound in \cite[Conjecture~4.3]{Heilman}.

\subsection*{Correlations tending to zero}
Let \(L=\log k,\ \ell=\log L,\ b=\lceil L^3\rceil\).
Then \(\delta=b/k\) and \(\mu=L-3\ell+o(1)\). By (5), for \(m\le j<k\),
\[
 \frac{s_j}{s_{j+1}}
 =1+\frac{\beta+O(h_j)}j+O(j^{-2}).
\]
Since \(h_j=O(\ell^2/L)\) and \(\sum_{j=m}^{k-1}1/j=\delta+O(\delta^2)\), summing logarithms and exponentiating gives
\[
 s_m/s_k=1+\delta\big(\beta+O(\ell^2/L)\big).
\]

To pass from \(s_m\) to \(A_{m,k}\), remove the region where \(u\ge d_m\) or \(v\ge d_m\). Consider first the contribution from \(u\ge d_m\). The bounds in the proof of (5) give
\[
 \int_{d_m}^{30L_m}\int_0^{L_m^{-12}} QF_r^{m-1}\dd v\dd u
 \le C L_m^{-6}\int_{d_m}^\infty u^{a-1}e^{-u}\dd u .
\]
Thus the error from small \(v\) carries the same tail integral as the main term. Combining this estimate with the bound on the main region, we find that the fraction of \(s_m\) lost on this side is at most
\[
\begin{aligned}
 &\frac{1+O(\ell^2/L)}{\Gamma(a)}
  \int_{d_m}^{\infty}u^{a-1}e^{-u}\dd u+O(m^{-20})\\
 &\hspace{2em}\le \delta\left(\frac{L^{-\lambda}}{\Gamma(a)}+O(\ell^2/L)\right).
\end{aligned}
\]
Indeed, the tail integral is at most \(d_m^{-\lambda}e^{-d_m}\). Since \(d_m=\mu+O(L^2/m)\), we have \(e^{-d_m}=\delta(1+O(L^2/m))\) and \(d_m^{-\lambda}=L^{-\lambda}(1+O(\ell/L))\).

By the discrete realization, \(B_k^\all(r)\ge S_r(A)\). A union bound on the two discarded regions and Proposition~\ref{prop:transfer} give \(B_k^\Sm(r)\ge p_k^2 A_{m,k}(r)\). By (3), the relative loss in enforcing the Smith criterion is \(O(\sqrt L/k)=o(\delta\ell^2/L)\). Hence
\[
 \frac{B_k^\Sm(r)}{s_k(r)}\ \ge\
 1+\delta\left(\beta-\frac{2L^{-\lambda}}{\Gamma(1-\lambda)}
                          -C\ell^2/L\right).               \tag{6}
\]
Here \(C>0\) depends only on \(r_{\max}\). For every \(\epsilon>0\) and all sufficiently large \(k\), we have \(B_k^\Sm(r)>s_k(r)\) throughout \((\log2+\epsilon)/\ell\le r\le r_{\max}\). Indeed, along any subsequence with \(r\to0\), we have \(\liminf\lambda\ell\ge\log2+\epsilon\), so the lower limit of the expression in parentheses is at least \(1-e^{-\epsilon}\). If \(r\) tends to a positive limit, the second term tends to zero and \(\beta\) has a positive limit. The claim follows by compactness.

\section{Flat interfaces under the Condorcet winner criterion}

Fix \(k\ge3\) and \(0<r<1\). Take the comparison vectors in \(\R^d\), where
\(d\ge D\), and write \(\gamma\) for standard Gaussian measure. Let
\[
 C_i=\{x:m_{ij}(x)>0\ \text{for all }j\ne i\},\qquad
 U=\bigcap_i\bigcup_{j\ne i}\{x:m_{ij}(x)<0\}.
\]
Candidate \(i\) is the Condorcet winner on \(C_i\). On \(U\), every
candidate loses at least one pairwise contest. These open sets are
pairwise disjoint and cover the space up to a subset of the finitely
many tie hyperplanes. The first three candidates have positive probability
of forming a directed cycle and beating all remaining candidates, so
\(\gamma(U)>0\). By symmetry the \(C_i\) have equal measure.
Thus a balanced \(\CWC\) rule \(P:\R^d\to\Delta_k\) equals \(e_i\) on
\(C_i\) and satisfies
\[
                  \int_U P_i\dd\gamma=\gamma(U)/k\qquad(1\le i\le k).
\]
We identify Gaussian rules that agree almost everywhere and impose
their constraints almost everywhere.

\subsection*{Exchanging sets of equal measure}
Let \(X,Z\) be independent standard Gaussian vectors and put
\(Y=rX+\sqrt{1-r^2}Z\). Write
\(T_r h(x)=\E h(rx+\sqrt{1-r^2}Z)\) for the Ornstein--Uhlenbeck operator.
The Gaussian noise stability of \(P\) is
\[
   S_r(P)=\E\langle P(X),P(Y)\rangle
         =\langle P,T_rP\rangle_{L^2(\gamma)} .
\]
Suppose a deterministic rule \(P\) has a flat interface in \(U\).
By this we mean that an affine hyperplane \(H\) cuts some open ball
contained in \(U\) into two regions labeled \(i\) and \(j\), with \(i\ne j\).
If exchanging the labels of two small balls of equal Gaussian measure in
\(U\) never increases stability, then
\[
                 T_r(P_i-P_j)|_H\ \text{is constant}. \tag{7}\label{eq:flat}
\]
Indeed, suppose \(T_r(P_i-P_j)\) takes different values at two points
of the interface patch. By continuity we can place a small ball on
the \(i\) side near the point with the lower value and another on the
\(j\) side near the point with the higher value, so that every value
on the first ball is strictly below every value on the second.
Shrinking one ball gives them the same positive Gaussian measure by
continuity in the radius. Let \(h\) be the change in \(P\) on exchanging
their labels. Then \(\langle h,T_rP\rangle_{L^2(\gamma)}>0\).
The pair \((X,Y)\) is exchangeable, so \(T_r\) is self-adjoint.
Composing two independent Gaussian perturbations gives
\(T_sT_t=T_{st}\). In particular,
\[
 S_r(P+h)-S_r(P)
 =2\langle h,T_rP\rangle_{L^2(\gamma)}
     +\norm{T_{\sqrt r}h}_{L^2(\gamma)}^2>0 .
\]
This contradiction proves constancy on the patch. Convolution of a
bounded function with a nondegenerate Gaussian density is real analytic,
since on each compact set of complex arguments the kernel admits an
integrable majorant. The identity theorem on \(H\) now gives \eqref{eq:flat}.

\subsection*{The supporting hyperplane}
Suppose the direction space of \(H\) contains a vector \(v\in C_i\)
and take \(x_0\in H\). As \(t\to\infty\), the probability that
\(r(x_0+tv)+\sqrt{1-r^2}Z\) belongs to \(C_i\) tends to \(1\).
The constant in \eqref{eq:flat} must then be \(1\), although the
transition kernel assigns positive probability to \(C_j\) at every
fixed point. This is impossible. The same argument excludes directions
in \(C_j\).

Extend the linearly independent margins \(m_{ab}\), \(a<b\), to a
linear coordinate system. If the equation of the direction space has
a nonzero coefficient on a margin not involving \(i\) or on an extra
coordinate, we may first prescribe \(m_{i\ell}>0\) for all \(\ell\ne i\)
and then solve for that coordinate. This gives a direction in \(C_i\).
Applying the same argument to \(j\) leaves only \(m_{ij}\), so
\(H=\{m_{ij}=c\}\).

Along \(H\), let the margins of a third candidate against all others
tend to positive infinity. That candidate wins after perturbation with
probability tending to \(1\), so the constant is zero. Next let the
margins of both \(i\) and \(j\) against all other candidates tend to
positive infinity along \(H\). With probability tending to \(1\), the
sign of the perturbed margin between \(i\) and \(j\) determines the
winner. This margin is normal with mean \(rc\) and variance \(1-r^2\).
Consequently
\[
                  0=2\Phi\bigl(rc/\sqrt{1-r^2}\bigr)-1 .
\]
Thus \(c=0\). In the absence of an improving exchange, every flat interface between \(i\) and \(j\) in \(U\)
lies in \(\{m_{ij}=0\}\).

\section{Edge reversals in the majority graph and Theorem~C}

Each choice of strict signs for the margins defines a nonempty open
convex region, which we call a chamber. A chamber is free if it has no
Condorcet winner. Since each edge points from the winner of the contest
to the loser, the free chambers correspond precisely to orientations of
the complete graph \(K_k\) in which every vertex has positive indegree.

\begin{lemma}\label{lem:flip}
Let a finite connected simple graph have more edges than vertices.
Any two orientations in which every vertex has positive indegree can
be joined by a sequence of single-edge reversals that preserve this
property at every step.
\end{lemma}

\begin{proof}
Given the current and target orientations, let \(D'\) consist of the
edges on which they differ, oriented as in the current orientation.
If the head of any such edge has indegree at least \(2\) in the current
orientation, reversing it reduces the number of disagreements by one.
Otherwise each edge of \(D'\) has a head of indegree \(1\), and these
heads are distinct. Each must have an outgoing edge in \(D'\) to have
positive indegree in the target orientation. Since there are as many
heads as edges, the edges of \(D'\) form vertex-disjoint directed cycles.

If any disagreements remain, choose one such cycle. Some vertex of
indegree at least \(2\) is reachable from it by a directed path.
Otherwise, every reachable vertex has indegree \(1\) and already has
a predecessor in the reachable set. Thus no edge enters the set,
and by definition none leaves it. Connectivity forces the set to be
the whole graph, contradicting the edge count.

Take a shortest directed path from the cycle to a vertex of indegree
at least \(2\). It meets the cycle only at its initial vertex and cannot
enter any other cycle of \(D'\), since the unique incoming edge at each
vertex of such a cycle belongs to that cycle. Reverse the path edges in
reverse order, giving the initial vertex one extra incoming edge.
Starting with the cycle edge entering this vertex, reverse the cycle
edges in order against the original orientation. Then restore the path
edges in order from the initial vertex. Each edge has a head of
indegree at least \(2\) just before its reversal. The net effect is to
remove precisely the disagreements on the chosen cycle. Induction on
the number of disagreements proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~C]
Suppose \(P\) is almost everywhere constant on
each open cell of a finite arrangement of affine hyperplanes, and no
exchange of two small balls of equal Gaussian measure increases stability.
Then \(P\) is almost everywhere constant in each free chamber.
Indeed, if two cells in a free chamber have different labels, join
interior points of the cells by a segment in the chamber. After
discarding duplicate hyperplanes, we can perturb the endpoints slightly
so the segment avoids all pairwise intersections of the hyperplanes.
At a crossing where the label changes, a small ball meets just one cutting hyperplane. By the
preceding section this interface lies in a tie hyperplane, whereas
all margins are nonzero in the chamber.

For \(k=3\) there are only two free chambers, so three labels cannot
all have positive measure in \(U\). Suppose \(k\ge4\). If two free
chambers differ only in the direction of \(e=\{a,b\}\), deleting \(e\)
leaves all indegrees positive, since both directions are admissible.
Thus the relative interior of the common wall lies in \(U\).
If the labels differ, the preceding section and linear independence
of the margins force the two labels to be \(a,b\).

Suppose reversing \(e\) changes the label for one pair of free chambers.
We claim that it then changes the label for every such pair.
The pairs correspond to orientations of \(K_k-e\) with all indegrees
positive. This graph is connected and has more edges than vertices,
so Lemma~\ref{lem:flip} applies. Each reversal of another edge \(f\)
in the lemma gives a square of free chambers, with horizontal moves
reversing \(e\) and vertical moves reversing \(f\).
Suppose the first row has labels \(a,b\). If the second row has a
common label \(c\), then \(c\in\{a,b\}\) forces \(f=e\), while
\(c\notin\{a,b\}\) forces \(f=\{a,c\}=\{b,c\}\). Both are impossible.
A second row \(b,a\) would also require \(f=e\). Hence the second
row has labels \(a,b\), proving the claim.

Two distinct edges \(e,f\) cannot both change labels.
The graph \(K_k-e-f\) is connected and has at least as many edges as
vertices, hence contains a cycle. Orient a cycle cyclically, direct a
spanning forest away from its roots on that cycle, and orient all
remaining edges arbitrarily. This gives every vertex positive indegree.
The four ways to restore \(e,f\) give a square in which each row must
have the two endpoints of \(e\) as labels and each column the two
endpoints of \(f\). The four labels, counted with multiplicity, would consist of two copies of each endpoint of \(e\) and also two copies of each endpoint of \(f\). This forces \(e=f\), a contradiction.

Finally apply Lemma~\ref{lem:flip} to \(K_k\). If no reversal changes
a label, all free chambers have the same label. If only one edge can
change a label, start at a pair witnessing such a change and follow
a sequence of reversals to any free chamber. The only possible labels
along the way are the two endpoints of that edge. Thus at most two
labels occur in the free chambers, contradicting the fact that every
label has mass \(\gamma(U)/k>0\) in \(U\).
\end{proof}

\section{Maximizers of the first-order projection}

Take \(d=D+k-1\) and let \(P:\R^d\to\Delta_k\) range over balanced
\(\CWC\) rules. Define
\[
 z_i(P)=\int xP_i(x)\dd\gamma(x),\qquad
 W(P)=\sum_i\norm{z_i(P)}^2,\qquad W_*=\max_P W(P).
\]
Thus \(W(P)\) is the squared \(L^2\) norm of the projection of \(P\)
onto the first Gaussian chaos. The feasible set contains the rule
that chooses uniformly on \(U\) and chooses \(i\) on \(C_i\).
It is a bounded closed convex subset of \(L^2(\gamma;\R^k)\), hence
weakly compact. The first moments are weakly continuous, so the
maximum is attained.

\begin{lemma}\label{lem:rigid}
Every rule \(P\) attaining \(W_*\) is deterministic almost everywhere.
The vectors \(z_i=z_i(P)\) are pairwise distinct, and there are
constants \(b_i\) such that almost everywhere on \(U\) the rule
chooses the index maximizing \(\langle z_i,x\rangle+b_i\).
\end{lemma}

\begin{proof}
Suppose \(z_i=z_j\) for \(i\ne j\). The restrictions of \(P_i\gamma\)
and \(P_j\gamma\) to \(U\) are nonatomic and have positive mass.
Choose distinct points in \(U\), one from each support, and disjoint
closed balls about them contained in \(U\). From each measure take
a submeasure proportional to its restriction to the corresponding
ball, with the same positive mass for both submeasures. Exchange
their labels. The resulting rule still takes values in the simplex,
is balanced and satisfies \(\CWC\). The two vectors become \(z_i+w\)
and \(z_j-w\), where \(w\) is the difference of the first moments of
the submeasures. Their barycenters lie in disjoint closed balls, so
\(w\ne0\). This increases \(W\) by \(2\norm{w}^2\), a contradiction.

Fix a maximizing rule \(P\) and its vectors \(z_i\).
Taking a one-sided derivative along the segment from \(P\) to any
feasible \(Q\) gives
\[
  2\int_U\sum_i (Q_i-P_i)\langle z_i,x\rangle\dd\gamma\le0 .
\]
Thus \(P\) also maximizes the corresponding linear functional.
Put \(q=\gamma(U)/k\) and minimize
\[
       \int_U\max_i(\langle z_i,x\rangle+b_i)\dd\gamma-q\sum_i b_i
\]
over \(\sum_i b_i=0\). The objective is continuous and bounded below by
\[
 \gamma(U)\max_i b_i-\int_U\max_i|\langle z_i,x\rangle|\dd\gamma .
\]
On the zero-sum subspace, \(\max_i b_i\to\infty\) as \(\norm{b}\to\infty\),
so a minimizer exists. The distinct slopes imply that ties have measure
zero, and the coordinate difference quotients of the integrand are
bounded in absolute value by \(1\). By dominated convergence, the
\(i\)th component of the gradient is the measure of the region in
\(U\) where the \(i\)th affine function is maximal, minus \(q\).
The components sum to zero, while at a constrained minimum the gradient
is orthogonal to the zero-sum subspace. Hence the gradient vanishes.
The pointwise maximizing choice is therefore feasible. Adding the
intercepts changes the linear functional by the same amount
\(q\sum_i b_i\) for every feasible rule, so \(P\) too must make the
unique maximizing choice almost everywhere.
\end{proof}

\begin{corollary}\label{cor:finitecuts}
Fix \(k,r\) and a nonnegative integer \(h\). Consider balanced deterministic
\(\CWC\) rules defined by at most \(h\) affine hyperplanes, allowing any
finite dimension \(d\ge D\). If this class is nonempty, its supremum of
noise stability is strictly less than the supremum over all balanced
deterministic \(\CWC\) rules in finite dimensions.
\end{corollary}

\begin{proof}
It suffices to retain the span of the comparison vectors and the
hyperplane normals. By rotational invariance of Gaussian measure we
may embed this span isometrically in \(\R^{D+h}\) with the comparison
vectors fixed. Along a maximizing sequence, pass to a subsequence with
a fixed number of hyperplanes and a fixed map from sign patterns to
labels. Pass to a further subsequence on which all unit normals converge
and all offsets converge in the extended real line. Infinite offsets
give constant signs. Off the remaining limiting hyperplanes the labels
converge almost everywhere. By dominated convergence the limit is
balanced, satisfies \(\CWC\), and has stability equal to the limit of
the stabilities. Hence the restricted supremum is attained, and
Theorem~C gives the strict inequality.
\end{proof}

By Lemma~\ref{lem:rigid}, every maximizer \(P\) of \(W\) is defined by
finitely many hyperplanes. For each fixed \(0<r<1\), Theorem~C gives
a balanced \(\CWC\) rule \(H\) with \(S_r(H)>S_r(P)\) by exchanging
the labels of two small balls. We may choose representatives of
\(P,H\) that are continuous off a finite union of hyperplanes and spheres.

\section{Limits of first-order projections}

\subsection*{From Gaussian partitions to ballots}
For each \(R\in\{P,H\}\) from the preceding section, we construct a sequence of exactly balanced deterministic \(\CWC\) rules whose maximum influence tends to zero and whose stability converges to \(S_s(R)\) for every \(0<s<1\).

Since \(d=D+k-1\le k!-1\), the isometry taking comparison vectors to the corresponding single-ballot functions extends to a linear isometry
\(\iota:\R^d\to L^2_0(S_k)\), where \(L^2_0\) denotes the mean-zero subspace.
Define \(\psi(\pi)\in\R^d\) by \(\langle v,\psi(\pi)\rangle=(\iota v)(\pi)\) and put
\[
 X_n=\frac1{\sqrt n}\sum_{t=1}^n\psi(\pi_t).
\]
Then \(m_{ij}(X_n)=M_{ij}\), and \(\psi\) has identity covariance matrix.
By the joint central limit theorem, \(X_n\) and its noisy copy converge in law to a pair of standard Gaussian vectors with cross-covariance \(sI_d\).

Choose a deterministic representative of \(R\) that equals \(e_i\) throughout each \(C_i\), and assign the remaining boundary points in any fixed way.
Let \(E\) be the union of the finitely many hyperplanes and spheres defining the partition, including all comparison hyperplanes.
Since \(\gamma(E)=0\), the law of \(R(X_n)\) converges to the uniform law on the labels, and its stability tends to \(S_s(R)\).
Resampling a ballot moves \(X_n\) by at most \(2\max_\pi\norm{\psi(\pi)}/\sqrt n\).
A change of winner requires \(X_n\) to lie within this distance of \(E\).
Apply the Portmanteau theorem to a fixed closed neighborhood of \(E\), then let its radius tend to zero. This proves that the maximum influence tends to zero.

To assign exactly \((k!)^n/k\) profiles to each label, reassign profiles from labels with a surplus to those with a deficit, using only profiles without a Condorcet winner.
By symmetry, \(\CWC\) forces the same number of profiles to each label, and this number is at most the target.
The fraction of profiles we need to reassign is therefore
\[
 \delta_n=\frac12\sum_{i=1}^k\left|\Prob(R(X_n)=e_i)-1/k\right|=o(1).
\]
For both noise and single-ballot resampling, the probability that either profile in the pair was reassigned is at most \(2\delta_n\). Thus the correction preserves both limits. In particular,
\[
 \begin{aligned}
 B_k^\CWC(r)&\ge S_r(H)>S_r(P),\\
 B_k^\CWC(s)&\ge S_s(P)\ge 1/k+sW_* \qquad (0<s<1).
 \end{aligned}
 \tag{7a}
\]
For the last inequality, decompose \(P\) orthogonally into its constant and linear parts and their orthogonal complement.
The operator \(T_s\) has eigenvalues \(1,s\) on the first two subspaces. On the orthogonal complement its quadratic form is nonnegative since \(T_s=T_{\sqrt s}^2\).

\subsection*{From ballots to a Gaussian limit}
Let \(f_n\) be any sequence of balanced \(\CWC\) rules with \(I(f_n)\to0\). Write \(N_n\) for the number of voters in the \(n\)th rule and put
\[
 a_{ti}(\pi_t)=\E[f_{n,i}\mid \pi_t]-1/k,\qquad
 A_{ni}=\sum_{t=1}^{N_n}a_{ti}(\pi_t),\qquad W_n=\sum_i\E A_{ni}^2 .
\]
Decompose the space of functions of each ballot into the constants and the mean-zero subspace, and take the corresponding tensor product expansion.
The noise operator multiplies a term with \(j\) mean-zero factors by \(s^j\).
Since \(\sum_i\E f_{n,i}^2\le1\), for \(0<s<1\) we have
\[
 \begin{aligned}
 1/k+sW_n\le S_s(f_n)&\le1/k+sW_n+s^2(1-1/k-W_n)\\
 &\le1/k+sW_n+s^2.
 \end{aligned} \tag{8}
\]
In this expansion \(\Inf_t(f_{n,i})\) is the sum of the squared norms of all terms involving ballot \(t\), since conditioning on the other ballots deletes precisely those terms.
In particular \(\E a_{ti}^2\le I(f_n)\), so
\(\norm{a_{ti}}_\infty\le\sqrt{k! I(f_n)}=o(1)\).
If every voter ranks \(i\) first, then \(i\) must win. Hence
\[
 k^{-N_n}(1-1/k)^2\le\Var(f_{n,i})\le N_n I(f_n),
\]
which implies \(N_n\to\infty\).

The vector \((M,A_n)\) is a sum of independent centered vectors, each of norm at most
\(\sqrt{D/N_n+k\,k!\,I(f_n)}=o(1)\). Thus the Lindeberg condition holds.
The covariance matrices are bounded. Pass to a subsequence along which they converge.
By the multivariate central limit theorem,
\[
 (M,A_n)\ \Longrightarrow\
 Lx:=\big((m_{ij}(x))_{i<j},(\langle x,v_i\rangle)_{i=1}^k\big),
 \qquad x\sim\gamma .
\]
Indeed, we can realize the limiting covariance matrix as a Gram matrix with first \(D\) vectors \(u_{ij}\).
Since \(\sum_i A_{ni}=0\), the projections of the remaining vectors onto the orthogonal complement of the comparison space span at most \(k-1\) dimensions. Thus \(d=D+k-1\) suffices.

\section{Incompatibility of optimality at two noise levels}

By compactness of \(\Delta_k\), pass to a further subsequence along which \((M,A_n,f_n)\) converges in law to \((Lx,V)\).
Set \(P(x)=g(Lx)\), where \(g(Lx)=\E[V\mid Lx]\). Balance passes to the limit.
The event that the margins make \(i\) a strict Condorcet winner and the output differs from \(e_i\) is open in the product space of margins and outputs.
Its probability is zero for each \(n\), hence also in the limit. Thus \(P\) satisfies \(\CWC\).

\subsection*{The first-order bound and equality}
Orthogonality gives \(\E[f_{n,i}A_{ni}]=\E A_{ni}^2\).
The products on the left have bounded second moments and are therefore uniformly integrable. The right side converges by convergence of the covariance matrices. Hence
\[
 \begin{aligned}
 w:=\lim_n W_n&=\sum_i\norm{v_i}^2
 =\sum_i\E[P_i(x)\langle x,v_i\rangle]\\
 &=\sum_i\langle z_i(P),v_i\rangle .
 \end{aligned}
\]
It follows that
\[
 W(P)-w=\sum_i\norm{z_i(P)-v_i}^2\ge0,\qquad w\le W(P)\le W_* .
\]
If \(w=W_*\), then \(W(P)=W_*\). By Lemma~\ref{lem:rigid}, \(P(x)\) is almost surely a vertex.
A simplex-valued random variable whose conditional mean is a vertex has conditional law concentrated at that vertex. Thus \(V=g(Lx)\) almost surely.

Apply the same central limit theorem jointly to the statistics of the original and noisy profiles.
Each summand is a centered function of a single ballot, so the cross-covariance matrix is \(r\) times the covariance matrix of either vector.
The joint limit is therefore \((Lx,Ly)\), where \(y=rx+\sqrt{1-r^2}Z\) and \(Z\) is an independent copy of \(x\).
The joint laws remain tight when we include both outputs. In every subsequential limit, the statistics and output on each side have the law of \((Lx,V)\). Thus the two outputs are \(g(Lx)\) and \(g(Ly)\) almost surely.
Since the inner product is bounded and continuous on \(\Delta_k\times\Delta_k\), along the chosen subsequence with \(w=W_*\) we have
\[
 S_r(f_n)\longrightarrow S_r(P)<B_k^\CWC(r). \tag{9}
\]
The strict inequality follows from (7a).

\subsection*{Proof of Theorem~B}
Fix \(k\ge3\) and \(0<r<1\). There exist \(0<\eta<r\) and \(\tau_0>0\) such that every balanced \(\CWC\) rule \(f\) with \(I(f)\le\tau_0\) satisfies
\[
 W(f)\le W_*-\eta\qquad\text{or}\qquad S_r(f)\le B_k^\CWC(r)-\eta ,
\]
where \(W(f)\) denotes the sum of the squared norms of the first-order projections in (8).
Otherwise, let \(\eta,\tau_0\) tend to zero and choose a sequence of rules violating both inequalities.
By (1), \(\limsup_n S_r(f_n)\le B_k^\CWC(r)\), and the preceding subsequence argument gives \(w\le W_*\).
Thus along the chosen subsequence \(w=W_*\) and \(S_r(f_n)\to B_k^\CWC(r)\), contradicting (9).
If \(W(f)\le W_*-\eta\), then (7a) and (8) give, for each \(0<s<\eta/2\),
\[
 S_s(f)\le 1/k+s(W_*-\eta)+s^2\le B_k^\CWC(s)-s\eta/2 .
\]
Consequently, no sequence with vanishing maximum influence can attain the two limiting suprema at \(r\) and \(s\) simultaneously.\qed

\section{The quantifiers in Problem~6.2 and the two-candidate case}

\subsection*{Sequences with vanishing maximum influence}
Heilman~\cite[Problem~6.2, p.~15]{Heilman} asks for a sequence \(g_{k,n}\) before quantifying over the correlation.
We first interpret the influence condition on this sequence as \(I(g_{k,n})\to0\).
Suppose the comparison inequality in Problem~6.2 holds. Fix \(r\), take the supremum over the competing rules subject to the stated influence bound, and let the error tend to zero. This gives
\(\lim_n S_r(g_{k,n})\ge B_k^\CWC(r)\).
The reverse inequality follows from \(I(g_{k,n})\to0\) and (1). Thus Theorem~B rules out such a sequence for \(k\ge3\).
The theorem leaves open the form of the optimal rules when the sequence may depend on \(r\).

For \(k=2\), \(\CWC\) forces the majority choice except in a tie. The tie probability tends to zero, so every \(\CWC\) rule differs in stability by \(o(1)\) from majority with uniform tie-breaking.
This majority rule is exactly balanced. Resampling a ballot can change its output only if the original unnormalized margin has absolute value at most \(2\), so its maximum influence vanishes.
It is therefore asymptotically optimal at all correlations simultaneously.

\subsection*{A common influence bound for all electorate sizes}
The opening condition in Problem~6.2 does not quantify the influence bound \(\tau\) for \(g_{k,n}\) separately.
If each choice of \(\tau\) must also bound the influences of every \(g_{k,n}\), including \(n=1\), then no such sequence exists for any \(k\ge2\).

Indeed, put \(p=1/k\). With one ballot, \(\CWC\) forces the top choice, so \(\tau\ge p(1-p)\).
The one-ballot rule itself is therefore an admissible competitor. Fix \(0<r<1\) and let the comparison error tend to zero. The required limit is at least \(p+r(1-p)\).
By (8),
\[
 \begin{aligned}
 S_r(g_{k,n})&\le p+rW_n+r^2(1-p-W_n)\\
 &=p+r(1-p)-r(1-r)(1-p-W_n),
 \end{aligned}
\]
so \(W_n\to1-p\).

Fix \(i\) and set \(f=g_{k,n,i}\) and \(U_n=p+\sum_t a_{ti}\).
Each coordinate has variance at most \(p(1-p)\), and \(k p(1-p)=1-p\). It follows that
\(\Var U_n\to p(1-p)\), \(\norm{f-U_n}_2\to0\), and \(\E[f(1-f)]\to0\).
Thus \(U_n^2-U_n\to0\) in probability.
The independent centered summands \(a_{ti}\) are bounded by \(1\) in absolute value and have bounded total variance.
In the expansion of the sixth moment of their sum, only terms in which every index appears at least twice contribute. The expectation of the absolute value of each such term is bounded by the product of the variances over its distinct indices.
Hence \(\sup_n\E|U_n|^6<\infty\), so \(U_n^2-U_n\to0\) in \(L^2\) as well.

Write \(v_t=\E a_{ti}^2\). The degree-two component of \(U_n^2-U_n\) is \(2\sum_{t<l}a_{ti}a_{li}\), with squared norm \(4\sum_{t<l}v_tv_l\to0\).
Choose \(t=t(n)\) maximizing \(v_t\). Since \(\sum_jv_j\to p(1-p)>0\) and
\[
 \Big(\sum_jv_j\Big)^2=\sum_jv_j^2+o(1)\le v_t\sum_jv_j+o(1),
\]
we have \(\sum_{j\ne t}v_j\to0\). Thus \(h=\E[f\mid\pi_t]=p+a_{ti}\) satisfies \(\norm{f-h}_2\to0\).
By the central limit theorem for the majority margins and the positive density of the limit, for all large \(n\) the remaining voters give a fixed candidate other than \(i\) an unnormalized margin greater than \(1\) against every opponent with probability at least \(c>0\).
This event is independent of \(\pi_t\) and forces \(f=0\). Hence \(\norm{f-h}_2^2\ge c\E h^2\ge cp^2\), a contradiction.

\appendix
\section{The first failure of the Borda bound}

For \(\mathcal A\in\{\CLC,\CWC,\Sm\}\), define
\[
 r_k^{\mathcal A}=\inf\{r\in(0,1):B_k^{\mathcal A}(r)>s_k(r)\},
 \qquad \inf\varnothing=+\infty .
\]
The bound refers to the limiting Borda stability \(s_k(r)\). Borda itself need not satisfy the imposed constraint.

\subsection*{An upper bound}
In the notation of Section~\ref{sec:gain}, put
\[
 F(r)=\lambda\ell+\log\Gamma(1-\lambda)+\log\beta-\log2.
\]
The leading coefficient of \(\delta\) in (6) is \(\beta(1-e^{-F(r)})\).
For \(r=O(1/\ell)\), the expansion \(\log\Gamma(1-\lambda)=\gamma_E\lambda+O(\lambda^2)\) gives
\[
 F(r)=r\ell-r^2\ell+(\gamma_E-2)r-\log2+O(r^3\ell+r^2),
\]
where \(\gamma_E\) is Euler's constant. Differentiating the defining formula for \(F\) gives \(F'(r)=\ell+O(1)\).
Set
\[
 r_{\rm app}=\frac{\log2}{\ell}
 +\frac{\log2\,(\log2+2-\gamma_E)}{\ell^2}.
\]
Then \(F(r_{\rm app})=O(\ell^{-2})\).
By the mean value theorem, there are constants \(C,c>0\) such that \(F(r)\ge c\ell^{-2}\) at \(r=r_{\rm app}+C\ell^{-3}\).
Since \(\beta\to1\), the leading coefficient is bounded below by a positive multiple of \(\ell^{-2}\), while the error inside the parentheses in (6) is \(O(\ell^2/L)=o(\ell^{-2})\).
As \(B_k^{\mathcal A}\ge B_k^\Sm\), all three constraints satisfy
\[
 r_k^{\mathcal A}\le r_{\rm app}+C\ell^{-3}
\]
for all sufficiently large \(k\).

\begin{corollary}
Assume Lu's conclusions on optimality and the first critical correlation for unrestricted balanced Gaussian partitions~\cite[Theorem~1.3 and (1.5)]{Lu}. Then for all three constraints,
\[
 r_k^{\mathcal A}=r_{\rm app}+O(\ell^{-3}).
\]
\end{corollary}

\begin{proof}
Identify each ballot with one of \(q=k!\) equiprobable symbols and append \(q-k\) zero coordinates to the output.
Fix \(k,r\) and \(\varepsilon>0\). Low-degree influences are bounded by the corresponding total influences. By Isaksson and Mossel~\cite[Theorem~7.1]{IM}, if the maximum influence is sufficiently small, there is a Gaussian partition with the same mean vector and stability differing by at most \(\varepsilon\).
The added coordinates have mean zero, so their cells are null. Discarding them gives a balanced Gaussian partition into \(k\) cells.

Under the stated assumption, for all sufficiently large \(k\) and \(0<r\le r_0(k)\), every such partition in any finite dimension has stability at most \(s_k(r)\), where \(r_0(k)=r_{\rm app}+O(\ell^{-3})\).
Taking the limit in (1) and then letting \(\varepsilon\downarrow0\) gives
\(B_k^{\mathcal A}(r)\le B_k^\all(r)\le s_k(r)\).
Hence \(r_k^{\mathcal A}\ge r_0(k)\), which together with the upper bound proves the claim.
\end{proof}

\section{A counterexample with an explicit number of candidates}

\begin{proposition}
Let \(k=10^{900}\), \(r=1/2\), and \(\varepsilon=1/(100k^2)\).
For every \(\tau>0\), there is an exactly balanced deterministic \(\CLC\) rule \(f\) such that
\[
 I(f)<\tau,\qquad S_r(f)>s_k(r)+\varepsilon .
\]
\end{proposition}

\begin{proof}
Write \(s_k=s_k(1/2)\). Since \(\log(k-1)>2000\), we may apply Zhang and Yang~\cite[Theorem~1]{ZY} with influence bound \(\tau/(8k)\).
This gives an exactly balanced deterministic rule on the first choices of \(n\) voters, with maximum coordinate influence less than \(\tau/(4k)\) and stability \(S\) satisfying
\[
 S>s_k+\frac1{20(k-1)^2}.
\]
Under independent uniform rankings, the first choices are independent and uniform and inherit the same resampling mechanism.
The limiting plurality stability in~\cite{ZY} also equals \(s_k\), since the covariance matrix of a single first-choice indicator vector is a positive multiple of the orthogonal projection onto the zero-sum subspace.

Add \(N\) ballots. Let \(D_N\) be the event that every unnormalized pairwise margin among the new ballots exceeds \(n\) in absolute value.
On \(D_N\), all pairwise outcomes agree with those of the full electorate.
If the original winner is the Condorcet loser among the new ballots, replace that winner by the next candidate in a fixed cyclic order. Otherwise keep the original winner.
On \(D_N^c\), choose the candidate ranked highest on the first ballot among those who are not Condorcet losers in the full electorate.
Both cases satisfy \(\CLC\).
Conditional on \(D_N\), each candidate is equally likely to be the loser, and the existence and identity of the loser are independent of the original winner.
Thus each candidate gains as much probability as it loses through reassignment. On \(D_N^c\), balance follows from symmetry under relabeling.

For fixed \(n,k\), the central limit theorem gives \(\Prob(D_N^c)\to0\).
The probability that resampling a ballot in the first group changes the original winner equals the sum of that ballot's influences over all output coordinates and is therefore less than \(\tau/4\).
When a ballot in the second group is resampled, each margin changes by at most \(2\). If \(D_N\) holds both before and after resampling, both absolute margins exceed \(n\ge1\), so no sign can change.
Thus resampling any ballot changes the final winner with probability at most \(\tau/4+2\Prob(D_N^c)\), and the maximum influence is eventually less than \(\tau\).

Write \(f_N\) for the modified rule. Recall from the proof of Lemma~\ref{lem:conn} that \(q_k\) is the probability that the Gaussian majority graph has a Condorcet winner, equivalently the probability that it has a Condorcet loser.
Conditional on the original winners agreeing on \(j\), the probability that \(j\) is the loser among the new ballots on either given side tends to \(q_k/k\).
A union bound over the two sides for failure of \(D_N\) or \(j\) being the Condorcet loser gives
\[
 \liminf_{N\to\infty} S_r(f_N)\ge (1-2q_k/k)S .
\]

Let \(x=\sqrt{1.9\log k}\). Since \(62<x<63\), the lower Mills bound gives
\(\bar\Phi(x)\ge\ph(x)x/(1+x^2)>k^{-0.95}/200\).
Thus \(\Phi(x)^{k-1}\le\exp(-k^{0.05}/400)<k^{-3}\).
Splitting the expectation \(q_k=k\E[\Phi(Z_1/\sqrt2)^{k-1}]\) according to whether \(Z_1>\sqrt2 x\) gives
\[
 q_k\le k\big(\bar\Phi(\sqrt2 x)+\Phi(x)^{k-1}\big)<2k^{-0.9}.
\]
If the maxima have the same index, either one maximum is below \(x\) or the two scores at some common index sum to at least \(2x\).
For each index this sum is centered Gaussian with variance \(3\), so
\[
 s_k\le 2\Phi(x)^k+k e^{-2x^2/3}<2k^{-4/15}.
\]
Write \(a_k=1/[20(k-1)^2]\). Since \(s_k+a_k<3k^{-4/15}\),
\[
 \frac{2q_k}{k}(s_k+a_k)<12k^{-13/6}<\frac1{100k^2}.
\]
As \(a_k>1/(20k^2)\), we obtain \((1-2q_k/k)(s_k+a_k)>s_k+\varepsilon\).
Taking \(N\) sufficiently large proves the proposition.
\end{proof}

\section*{AI disclosure}
GPT-6.3 Astra gave the proof. The authors revised and formalized it.


\begin{thebibliography}{9}

\bibitem{Heilman}
S.~Heilman, \emph{Noise stability of ranked choice voting},
preprint, 2022, \href{https://arxiv.org/abs/2209.11183}{arXiv:2209.11183}.

\bibitem{IM}
M.~Isaksson and E.~Mossel,
\emph{Maximally stable Gaussian partitions with discrete applications},
Israel J. Math. \textbf{189} (2012), 347--396.
Theorem numbering follows
\href{https://arxiv.org/abs/0903.3362v3}{arXiv:0903.3362v3}.

\bibitem{Lu}
Z.~Lu, \emph{Symmetry breaking and phase transitions in Gaussian noise stability},
preprint, 2026, \href{https://arxiv.org/abs/2612.31389v1}{arXiv:2612.31389v1}.

\bibitem{ZY}
Y.~Zhang and Y.~Yang,
\emph{A counterexample to Plurality is Stablest for many candidates},
preprint, 2026,
\href{https://hexagonmath.org/pdf/2612.05022v2}{Hexagon 2612.05022v2}.

\end{thebibliography}
\end{document}